\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{Nm}}
\title{Second moments of pattern counts in dual Melas codewords}
\author{David Niedbala Giraudin}
\address{Meaux, France}
\thanks{ORCID 0009-0009-1526-1178}
\date{9 November 2026}
\begin{document}
\begin{abstract}
Let $\alpha$ be a primitive element of $\F_{2^k}$ and, for $c\in\F_{2^k}^*$, let
$S_c=(\Tr(\alpha^i+c\alpha^{-i}))_{0\le i\le 2^k-2}$ be the corresponding codeword of the dual Melas code.
Let $X_{k,c}(w)$ be the number of occurrences of a uniformly random pattern $w\in\F_2^k$ in $S_c$.
Sac Himelfarb and Schwartz conjectured that $X_{k,c_k}$ converges to the Poisson law $\mathcal P(1)$ for every choice
of $c_k\in\F_{2^k}^*$; they proved that the second factorial moment satisfies $\limsup M_2\le 2$, and $M_2\to1$ for almost every sequence $(c_k)$.
We prove that $|M_2^{(k,c)}-1|\le 2^{-(1/22+o(1))k}$ uniformly in $c\in\F_{2^k}^*$ and in the primitive element $\alpha$.
Thus the second factorial moment converges to $1$ for every sequence $(c_k)$.
The proof expresses $M_2$ through a norm form of the quadratic extension $\F_2(x)/\F_2(x+x^{-1})$,
which turns it into a bilinear Kloosterman sum of full length, and bounds the latter in characteristic two.
We also show that the counts $N_w(S_c)$, as functions of $(w,c)$, are the fibre sizes of a family of quadratic maps,
and deduce that for almost every sequence of patterns $w_k$ the first two factorial moments of $c\mapsto N_{w_k}(S_c)$ converge to $1$,
as they would under the Poisson law conjectured by Sac Himelfarb and Schwartz for fixed patterns.
\end{abstract}
\maketitle

\section{Statement}

Let $k\ge3$, $F=\F_{2^k}$, $n=2^k-1$, $\chi(z)=(-1)^{\Tr(z)}$ where $\Tr=\Tr_{F/\F_2}$, and let $\alpha\in F$ be primitive.
For $c\in F^*$ put $S_c(i)=\Tr(\alpha^i+c\alpha^{-i})$, $i\in\mathbb Z/n$. As in \cite{SHS}, for $w\in\F_2^k$ let $N_w$ be the number of
$i\in\mathbb Z/n$ with $(S_c(i),\dots,S_c(i+k-1))=w$ (indices mod $n$), let $X_{k,c}(w)=N_w$ on $\F_2^k$ with the uniform measure, and
\[
M_2^{(k,c)}=\mathbb E\big[X_{k,c}(X_{k,c}-1)\big]=2^{-k}\sum_{w\in\F_2^k}N_w(N_w-1).
\]
For $N\ge2$ let $\tau_N$ denote the maximal number of monic divisors of a nonzero polynomial of degree $\le N$ in $\F_2[s]$.

\begin{theorem}\label{thm:main}
For all $k\ge3$, all primitive $\alpha\in\F_{2^k}$ and all $c\in\F_{2^k}^*$,
\[
\big|M_2^{(k,c)}-1\big|\;\le\;2^{-k}\Big(1+k^3\,C_k\,2^{21k/22}\Big),\qquad C_k=8+2\,(12\,\tau_{3k})^{1/4},
\]
and $\tau_N\le (N+1)^{2\sqrt N}\,2^{2N/\log_2 N}=2^{o(N)}$. In particular
$\max_{c\in F^*}|M_2^{(k,c)}-1|\le 2^{-(1/22+o(1))k}$, and $M_2^{(k,c_k)}\to1$ for every sequence $c_k\in\F_{2^k}^*$.
\end{theorem}

Conjecture~35 of \cite{SHS} asserts convergence in distribution to $\mathcal P(1)$, and \cite{SHS} proposes to prove it through the convergence of all factorial moments;
Theorem~\ref{thm:main} establishes the second of these steps uniformly in $c$. Compare \cite[Theorem~37]{SHS}, which gives
$\limsup_k M_2^{(k,c_k)}\le2$ for every sequence and $M_2^{(k,c_k)}\to1$ for almost every sequence.
Since $M_1^{(k,c)}=1-2^{-k}$, Theorem~\ref{thm:main} also gives $\operatorname{Var}(X_{k,c})\to1$ uniformly in $c$.
The exponent $1/22$ is not optimised.

Throughout, $P_\ell\subset\F_2[x]$ (or $\F_2[s]$) denotes the set of polynomials of degree $<\ell$ (including $0$).

\section{Zero windows and the norm $h(\alpha)h(\alpha^{-1})$}

Let $m_\alpha$, $m_{\alpha^{-1}}$ be the minimal polynomials of $\alpha,\alpha^{-1}$ over $\F_2$. They are distinct: otherwise
$\alpha^{-1}=\alpha^{2^j}$ with $0\le j<k$, so $n\mid 2^j+1\le 2^{k-1}+1<n$. Put $M=m_\alpha m_{\alpha^{-1}}$ (degree $2k$),
$R=\F_2[x]/(M)$, and identify $R\cong F\times F$ by $h\mapsto (h(\alpha),h(\alpha^{-1}))$. For $h\in R$ put $\Nm(h)=h(\alpha)h(\alpha^{-1})\in F$.
Every $h\in P_k\setminus\{0\}$ satisfies $h(\alpha)\ne0\ne h(\alpha^{-1})$, since $\deg h<k$.

\begin{lemma}[cf.\ {\cite[Theorems~12--13]{SHS}}]\label{lem:zero}
There is $\kappa\in F^*$, depending only on $\alpha$, with the following property. For $P,Q\in F^*$ let $s_i=\Tr(P\alpha^i+Q\alpha^{-i})$ and
let $Z(P,Q)$ be the number of $i\in\mathbb Z/n$ with $s_i=s_{i+1}=\dots=s_{i+k-1}=0$. Then
\[
Z(P,Q)=\rho(\kappa PQ),\qquad \rho(v)=\#\{h\in P_k\setminus\{0\}:\ \Nm(h)=v\}.
\]
\end{lemma}

\begin{proof}
Let $\tau:R\to\F_2$ send $z$ to the coefficient of $x^{2k-1}$ of its representative of degree $<2k$. The pairing $(z,w)\mapsto\tau(zw)$ is
nondegenerate: on the basis $x^0,\dots,x^{2k-1}$ its Gram matrix $(\tau(x^{a+b}))$ vanishes for $a+b<2k-1$ and equals $1$ for $a+b=2k-1$.
Hence every $\F_2$-linear form on $R$ is $\tau(\varphi\,\cdot)$ for a unique $\varphi\in R$.
Every linear form on $F\times F$ is $(z_1,z_2)\mapsto\Tr(Az_1+Bz_2)$; write $\tau(z)=\Tr(A_0z(\alpha)+B_0z(\alpha^{-1}))$. If $A_0=0$, then
$\tau(zw)=0$ for $z=(1,0)$ and all $w$, contradicting nondegeneracy; so $A_0\ne0$, and likewise $B_0\ne0$. Put $\kappa=(A_0B_0)^{-1}$.

Let $\Lambda(z)=\Tr(Pz(\alpha)+Qz(\alpha^{-1}))$, so $s_i=\Lambda(x^i)$, and let $\varphi\in R$ with $\Lambda=\tau(\varphi\,\cdot)$. Comparing the two
expressions of $\Lambda$ gives $P=A_0\varphi(\alpha)$ and $Q=B_0\varphi(\alpha^{-1})$, so $\varphi\in R^*$ and $\Nm(\varphi)=\kappa PQ$.
Now $s_{i+j}=\tau(x^i\varphi\cdot x^j)$. The annihilator $\mathcal A=\{w\in R:\tau(wx^j)=0,\ 0\le j<k\}$ of the $k$-dimensional space $P_k$
has dimension $k$, and it contains $P_k$, because for $\deg w<k$ and $j<k$ the product $wx^j$ has degree $\le 2k-2$. Hence $\mathcal A=P_k$,
and the window at $i$ is zero if and only if $h_i:=x^i\varphi\in P_k$.

Since $x$ has order $n$ in $R^*$ (its image is $(\alpha,\alpha^{-1})$), the elements $h_i$, $i\in\mathbb Z/n$, are distinct, and
$\Nm(h_i)=\Nm(\varphi)$. Conversely, let $h\in P_k\setminus\{0\}$ with $\Nm(h)=\Nm(\varphi)$. Then $h(\alpha)/\varphi(\alpha)=\alpha^i$ for a unique
$i\in\mathbb Z/n$, and $h(\alpha^{-1})=\Nm(\varphi)/h(\alpha)=\varphi(\alpha^{-1})\alpha^{-i}$, so $h=h_i$ in $R$. Thus
$Z(P,Q)=\rho(\Nm\varphi)=\rho(\kappa PQ)$.
\end{proof}

\begin{proposition}\label{prop:M2}
With $\kappa$ as in Lemma~\ref{lem:zero}, for every $c\in F^*$,
\[
M_2^{(k,c)}=1-2^{-k}+2^{-k}\,W(c),\qquad W(c)=\sum_{h\in P_k\setminus\{0\}}\chi\!\Big(\frac{\kappa c}{\Nm(h)}\Big).
\]
\end{proposition}

\begin{proof}
$2^kM_2^{(k,c)}$ is the number of ordered pairs $i\ne i'$ in $\mathbb Z/n$ with equal windows. Writing $i'=i+d$, $d\not\equiv0$, the windows at
$i$ and $i+d$ coincide if and only if the sequence $S_c(i)+S_c(i+d)=\Tr\big((1+\alpha^d)\alpha^i+c(1+\alpha^{-d})\alpha^{-i}\big)$ has a zero
window at $i$. By Lemma~\ref{lem:zero}, with $t=\alpha^d\ne1$ and $(1+t)(1+t^{-1})=t+t^{-1}$,
\[
2^kM_2^{(k,c)}=\sum_{t\in F^*\setminus\{1\}}\rho\big(\kappa c\,(t+t^{-1})\big).
\]
For $v\in F^*$, the equation $t+t^{-1}=v$, i.e.\ $(t/v)^2+(t/v)=v^{-2}$, has $1+\chi(v^{-1})$ solutions $t$, all different from $0$ and $1$;
and $t+t^{-1}\ne0$ for $t\ne1$. Hence $2^kM_2^{(k,c)}=\sum_{v\in F^*}(1+\chi(v^{-1}))\rho(\kappa cv)$. The first part equals
$\sum_{u\in F^*}\rho(u)=2^k-1$. In the second part put $u=\kappa cv=\Nm(h)$, so that $v^{-1}=\kappa c/\Nm(h)$; it equals $W(c)$.
\end{proof}

\begin{remark}
Proposition~\ref{prop:M2} gives another expression for the quantity in formula (8) of \cite{SHS}.
\end{remark}

\section{The norm form of $\F_2(x)/\F_2(s)$, $s=x+x^{-1}$}

Let $A=\F_2[s]$ and $O=\F_2[x,x^{-1}]=A[x]$, where $x^2+sx+1=0$. The involution $x\mapsto x^{-1}$ fixes $s$, so for $h\in\F_2[x]$ there is a unique
$N(h)\in A$ with $h(x)h(x^{-1})=N(h)(x+x^{-1})$. Put $\beta=\alpha+\alpha^{-1}$; then $\Nm(h)=N(h)(\beta)$.

The field $\F_2(\beta)$ is all of $F$: otherwise $k=2j$, $\beta\in\F_{2^j}$, and $\alpha,\alpha^{-1}$ are the two roots of $X^2+\beta X+1$ over
$\F_{2^j}$, so $\alpha^{2^j}=\alpha^{-1}$ and $n\mid 2^j+1$, which is impossible. Let $m_\beta\in A$ be the minimal polynomial of $\beta$ (irreducible, of degree $k$).
Then $y\mapsto y(\beta)$ is a bijection from $P_k\subset A$ onto $F$, and from $P_\ell$ onto an $\F_2$-subspace $U_\ell$ of dimension $\ell$, for $\ell\le k$.

Define $\chi_0:A\to\{0,\pm1\}$ by $\chi_0(D)=0$ if $s\mid D$, and $\chi_0(D)=(-1)^{D_1}$ if $D=1+D_1s+\dots$. It is completely multiplicative.

\begin{proposition}\label{prop:norm}
For $P\in A\setminus\{0\}$ with $\deg P<k$,
\[
r(P):=\#\{h\in P_k:\ N(h)=P\}=(k-\deg P)\sum_{D\mid P}\chi_0(D).
\]
Moreover $N(h)\ne0$ and $\deg N(h)<k$ for every $h\in P_k\setminus\{0\}$.
\end{proposition}

\begin{proof}
Write $h=x^ah_0$ with $h_0(0)=1$ and $e=\deg h_0$. Then $N(h)=N(h_0)$, and the Laurent polynomial $h_0(x)h_0(x^{-1})$ has extreme terms $x^{\pm e}$,
so $N(h_0)$ has degree exactly $e\le\deg h<k$.

$O$ is a localisation of $\F_2[x]$, hence a principal ideal domain, integral over $A$; it is the integral closure of $A$ in $\F_2(x)$, and
$N$ is the norm of the quadratic extension $\F_2(x)/\F_2(s)$. The units of $O$ are the monomials $x^j$, so each nonzero ideal of $O$ has a unique
generator $h_0\in\F_2[x]$ with $h_0(0)=1$, and its norm is $N(h_0)A$. Hence $\#\{h_0:h_0(0)=1,\ N(h_0)=P\}$ is the number $a(P)$ of ideals of $O$ of
norm $PA$. Since $O=A[x]$, the decomposition of a prime $Q$ of $A$ in $O$ follows that of $X^2+\bar sX+1$ over $A/Q$. For $Q=s$ this is $(X+1)^2$
(ramified). For $Q\ne s$ put $\theta=\bar s\ne0$; the polynomial is separable, and it has a root if and only if $Y^2+Y=\theta^{-2}$ does, i.e.\ iff
$\Tr_{(A/Q)/\F_2}(\theta^{-1})=0$. This trace is the sum of the inverses of the roots of $Q=1+q_1s+\dots$, namely $q_1$. Thus $Q$ splits iff
$\chi_0(Q)=1$ and is inert iff $\chi_0(Q)=-1$, and the standard count gives $a=1*\chi_0$. Finally $h=x^ah_0$ with $\deg h<k$ allows
$a\in\{0,\dots,k-1-e\}$, which is $k-\deg P$ choices.
\end{proof}

\begin{corollary}\label{cor:bil}
Put $\lambda=\kappa c$ and $\bar y=y(\beta)^{-1}$ for $y\in A\setminus\{0\}$ of degree $<k$. Then
\[
W(c)=\sum_{\substack{D,E\in A\setminus\{0\}\\ \deg D+\deg E\le k-1}}(k-\deg D-\deg E)\,\chi_0(D)\,\chi(\lambda\,\bar D\,\bar E).
\]
\end{corollary}

\begin{proof}
By Propositions~\ref{prop:M2} and \ref{prop:norm}, $W(c)=\sum_{P}r(P)\chi(\lambda/P(\beta))$, and $r(P)=(k-\deg P)\sum_{DE=P}\chi_0(D)$.
\end{proof}

\section{Estimates in characteristic two}

\begin{lemma}[Weil \cite{W}]\label{lem:weil}
For $a,b\in F^*$, $\big|\sum_{z\in F^*}\chi(az+b/z)\big|\le 2\cdot2^{k/2}$; and $\sum_{z\in F^*}\chi(b/z)=-1$.
\end{lemma}

\begin{lemma}\label{lem:inc}
Let $0\le\ell\le k-1$ and $\mu\in F^*$. Then
\[
\Big|\sum_{\deg y=\ell}\chi(\mu\bar y)\Big|\le 2^{k/2+3},\qquad \Big|\sum_{\deg y=\ell}\chi_0(y)\chi(\mu\bar y)\Big|\le 2^{k/2+3}.
\]
\end{lemma}

\begin{proof}
For $\ell'\le k$ and $\eta\in F$, write $\mathbf 1_{U_{\ell'}}(z)=2^{\ell'-k}\sum_{\xi\in U_{\ell'}^\perp}\chi(\xi z)$, where $U^\perp$ is the annihilator
for $(z,\xi)\mapsto\Tr(z\xi)$, of size $2^{k-\ell'}$. Then
$\sum_{z\in U_{\ell'}\setminus\{0\}}\chi(\mu z^{-1}+\eta z)=2^{\ell'-k}\sum_{\xi}\sum_{z\in F^*}\chi(\mu z^{-1}+(\eta+\xi)z)$, which by
Lemma~\ref{lem:weil} has absolute value $\le 2\cdot2^{k/2}+1$. The polynomials of exact degree $\ell$ are $P_{\ell+1}\setminus P_\ell$, giving
the first bound with $\eta=0$. For the second, $\chi_0(y)=\frac12\big((-1)^{y_1}-(-1)^{y_0+y_1}\big)$ for all $y$, and $y\mapsto y_1$, $y\mapsto y_0+y_1$
are linear forms on $P_k\cong F$, i.e.\ of the shape $z\mapsto\Tr(\eta z)$; this gives four sums of the previous type with weight $\frac12$.
\end{proof}

\begin{lemma}[divisor bound]\label{lem:div}
For $N\ge2$, $\tau_N\le(N+1)^{2\sqrt N}2^{2N/\log_2N}$.
\end{lemma}

\begin{proof}
Let $f=\prod Q^{e_Q}$, $\deg f\le N$, and $L=\lceil(\log_2N)/2\rceil\ge1$. There are at most $2^{L}\le2\sqrt N$ primes of degree $<L$, each
contributing a factor $e_Q+1\le N+1$. Primes of degree $\ge L$ contribute $\prod(e_Q+1)\le2^{\sum e_Q}\le 2^{N/L}\le 2^{2N/\log_2 N}$.
\end{proof}

The next lemma is Bagshaw's Lemma~5.3 \cite{Bag}, whose proof uses no hypothesis on $q$ and no exponential sums; we give it with
explicit constants for $q=2$ and irreducible modulus.

\begin{lemma}\label{lem:I}
Let $1\le\ell\le k$, $a\in F^*$, and $I(a)=\#\{(y_1,y_2)\in(P_\ell\setminus\{0\})^2:\bar y_1+\bar y_2=a\}$. Then
$I(a)\le\tau_{3k}\big(1+2^{(3\ell-k)/2}\big)$.
\end{lemma}

\begin{proof}
Let $\tilde a\in P_k$ with $\tilde a(\beta)=a$, and $k_0=\lceil(k+\ell)/2\rceil-1\in[1,k-1]$. The linear map sending $u\in P_{k_0+1}$ to the coefficients of
$s^{k-k_0},\dots,s^{k-1}$ of $\tilde au\bmod m_\beta$ goes from dimension $k_0+1$ to dimension $k_0$, so there is $u\ne0$, $\deg u\le k_0$, with
$v:=\tilde au\bmod m_\beta$ of degree $\le k-k_0-1$. Also $v\ne0$, as $m_\beta\nmid\tilde a$ and $m_\beta\nmid u$.
For a solution, $u(y_1+y_2)\equiv vy_1y_2\pmod{m_\beta}$, so $G:=u(y_1+y_2)+vy_1y_2=t\,m_\beta$ with $t\in A$, and
$\deg G\le\max(k_0+\ell-1,\ k-k_0-1+2\ell-2)$. With $(k+\ell)/2-1\le k_0\le(k+\ell-1)/2$, this gives $\deg t\le(3\ell-k-3)/2$, hence at most
$1+2^{(3\ell-k)/2}$ possible $t$ (the term $1$ accounts for $t=0$). For fixed $t$,
\[
(vy_1+u)(vy_2+u)=u^2+vt\,m_\beta=:N_t ,
\]
and $N_t\ne0$, since otherwise $m_\beta\mid u$. The divisor $vy_1+u$ of $N_t$ determines $y_1$ and then $y_2$, and $\deg N_t\le3k$. So each
$t$ accounts for at most $\tau_{3k}$ solutions.
\end{proof}

\begin{lemma}[energy]\label{lem:E}
For $1\le\ell\le k$ and $Y\subseteq P_\ell\setminus\{0\}$, the additive energy
$E(Y)=\#\{(y_1,\dots,y_4)\in Y^4:\bar y_1+\bar y_2=\bar y_3+\bar y_4\}$ satisfies $E(Y)\le 2^{2\ell}\big(1+\tau_{3k}(1+2^{(3\ell-k)/2})\big)$.
\end{lemma}

\begin{proof}
$E(Y)\le E(P_\ell\setminus\{0\})=\sum_{a\in F}I(a)^2$ with $I(0)=2^\ell-1$ (in characteristic two $\bar y_1=\bar y_2$ iff $y_1=y_2$), and
$\sum_{a\ne0}I(a)^2\le\max_{a\ne0}I(a)\sum_aI(a)\le\max_{a\ne0}I(a)\,2^{2\ell}$. Apply Lemma~\ref{lem:I}.
\end{proof}

\begin{lemma}[bilinear bound]\label{lem:bil}
Let $X,Y\subseteq P_k\setminus\{0\}$, $|\alpha_x|\le1$, and $\lambda\in F^*$. Then
$S=\sum_{x\in X}\sum_{y\in Y}\alpha_x\chi(\lambda\bar x\bar y)$ satisfies $|S|^4\le |X|^3\,2^k\,E(Y)$.
\end{lemma}

\begin{proof}
By Cauchy--Schwarz, $|S|^2\le|X|\sum_{x\in X}|\sum_y\chi(\lambda\bar x\bar y)|^2=|X|\sum_{z\in F}\nu(z)\sum_{x\in X}\chi(\lambda\bar xz)$, where
$\nu(z)=\#\{(y_1,y_2)\in Y^2:\bar y_1+\bar y_2=z\}$. By Cauchy--Schwarz again and orthogonality,
$|S|^2\le|X|\big(\sum_z\nu(z)^2\big)^{1/2}\big(\sum_{z\in F}|\sum_{x\in X}\chi(\lambda\bar xz)|^2\big)^{1/2}=|X|\,E(Y)^{1/2}(2^k|X|)^{1/2}$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

By Corollary~\ref{cor:bil}, $W(c)=\sum_{d+e\le k-1}(k-d-e)S_{d,e}$ with
$S_{d,e}=\sum_{\deg D=d}\sum_{\deg E=e}\chi_0(D)\chi(\lambda\bar D\bar E)$, $d,e\ge0$. There are at most $k(k+1)/2$ pairs and the weights are
$\le k$, so $|W(c)|\le k^3\max_{d,e}|S_{d,e}|$. Each $S_{d,e}$ satisfies:
\begin{itemize}
\item[(i)] $|S_{d,e}|\le2^{d+e}$;
\item[(ii)] $|S_{d,e}|\le 2^{d}\cdot2^{k/2+3}$ and $|S_{d,e}|\le 2^{e}\cdot2^{k/2+3}$ (fix one variable, Lemma~\ref{lem:inc});
\item[(iii)] $|S_{d,e}|^4\le 2^{3d+k}E(Y_e)\le 12\,\tau_{3k}\,2^{3d+2e+k}\max\big(1,2^{(3e+3-k)/2}\big)$ (Lemmas~\ref{lem:bil} and \ref{lem:E},
with $Y_e$ the polynomials of degree $e$, $Y_e\subseteq P_{e+1}$, and $1+\tau(1+z)\le3\tau\max(1,z)$).
\end{itemize}
Let $\eta=1/22$. If $\min(d,e)\le(1/2-\eta)k$, (ii) gives $|S_{d,e}|\le 8\cdot2^{(1-\eta)k}$. If $d+e\le(1-\eta)k$, (i) gives
$|S_{d,e}|\le2^{(1-\eta)k}$. Otherwise $\min(d,e)>(1/2-\eta)k$ and $d+e\le k-1$, so $\max(d,e)<(1/2+\eta)k$, and (iii) gives
\[
\frac{|S_{d,e}|^4}{2^{4(d+e)}}\le12\tau_{3k}\max\big(2^{k-d-2e},\,2^{(k+3)/2-d-e/2}\big)\le 12\tau_{3k}\,2^{3/2}\,2^{(-1/4+3\eta/2)k},
\]
because $k-d-2e<(-1/2+3\eta)k$ and $(k+3)/2-d-e/2<(-1/4+3\eta/2)k+3/2$. As $-\frac1{16}+\frac{3\eta}{8}=-\frac1{22}$ and $d+e<k$, we get
$|S_{d,e}|\le(12\tau_{3k})^{1/4}2^{3/8}\,2^{21k/22}$. Hence $|W(c)|\le k^3C_k2^{21k/22}$, and Proposition~\ref{prop:M2} gives the theorem,
with Lemma~\ref{lem:div} for $\tau_{3k}$. \qed

\section{Fixed pattern, random codeword}

For $w\in\F_2^k$ let $X_w$ be the random variable $c\mapsto N_w(S_c)$ on $F^*$ with the uniform measure.
It is conjectured in \cite[\S V-D]{SHS} that $X_{w_k}\to\mathcal P(1)$ for almost every $(w_k)\in\prod_k\F_2^k$ (product of uniform measures); this fails for $w_k=0^k$.

Let $\psi:F\to F$ be the $\F_2$-linear bijection $g(\alpha)\mapsto g(\alpha^{-1})$ ($g\in P_k$), and for $\delta\in F$ put $\Phi_\delta(y)=y\psi(y)+\delta y$.

\begin{proposition}[cf.\ {\cite[Theorem~13]{SHS}}]\label{prop:dual}
There is an $\F_2$-linear bijection $w\mapsto\delta_w$ from $\F_2^k$ onto $F$, with $\delta_0=0$, such that for all $w$ and all $c\in F^*$
\[
N_w(S_c)=\#\{y\in F:\ \Phi_{\delta_w}(y)=\kappa c\}.
\]
\end{proposition}

\begin{proof}
Keep the notation of the proof of Lemma~\ref{lem:zero}, with $P=1$, $Q=c$. Let $A_w=\{z\in R:\tau(zx^j)=w_j,\ 0\le j<k\}$. By nondegeneracy $A_w$
is a coset $z_w+P_k$ of the annihilator $P_k$, and $z_w$ may be chosen $\F_2$-linear in $w$. The window of $S_c$ at $i$ equals $w$ iff $x^i\varphi\in A_w$.
As in Lemma~\ref{lem:zero}, the units $h\in A_w$ with $\Nm(h)=\Nm(\varphi)=\kappa c$ are exactly the elements $x^i\varphi\in A_w$, one for each such $i$.
Write $(z_w(\alpha),z_w(\alpha^{-1}))=(p,q)$; for $g\in P_k$ with $g(\alpha)=y$, $\Nm(z_w+g)=(p+y)(q+\psi(y))=y'(\psi(y')+\delta_w)$ with $y'=y+p$ and
$\delta_w=\psi(p)+q$, which does not depend on the choice of $z_w$ in its coset. Every solution of $y'(\psi(y')+\delta_w)=\kappa c\ne0$ gives a unit.
The map $w\mapsto\delta_w$ is linear, and $\delta_w=0$ iff $(p,q)$ lies in the image of $P_k$, i.e.\ iff $A_w=P_k$, i.e.\ iff $w=0$. Hence it is bijective.
\end{proof}

Thus the matrix $(N_w(S_c))_{w,c}$ is the matrix of fibre sizes $\#\Phi_\delta^{-1}(\lambda)$, $\delta\in F$, $\lambda\in F^*$: its rows ($c$ fixed) are the
objects of Conjecture~35 of \cite{SHS}, its columns ($w$ fixed) those of \cite[\S V-D]{SHS}.

\begin{lemma}\label{lem:pairs}
Let $\Sigma_0=\#\{(a,b)\in(F^*)^2: a\psi(b)=b\psi(a)\}$. Then $\Sigma_0\le 6k^22^k$.
\end{lemma}

\begin{proof}
With $a=g(\alpha)$, $b=h(\alpha)$, $g,h\in P_k\setminus\{0\}$, the condition reads $B(g,h)(\beta)=0$ with $B(g,h)=N(g+h)+N(g)+N(h)\in A$ of degree $<k$; hence
$B(g,h)=0$, i.e.\ $g(x)h(x^{-1})=h(x)g(x^{-1})$. Write $g=x^ad g_1$, $h=x^bdh_1$ with $d,g_1,h_1$ of constant term $1$ and $\gcd(g_1,h_1)=1$. Cancelling
$d(x)d(x^{-1})$ and writing $f^*(x)=x^{\deg f}f(x^{-1})$, the condition becomes $x^{2(a-b)+\deg g_1-\deg h_1}g_1h_1^*=g_1^*h_1$; comparing constant terms,
$2(a-b)=\deg h_1-\deg g_1$ and $g_1h_1^*=g_1^*h_1$, whence $g_1\mid g_1^*$, $g_1^*=g_1$ and $h_1^*=h_1$. There are at most $2^{e/2}$ palindromes of degree
$e$ with constant term $1$, at most $2^{\delta}$ choices of $d$ of degree $\delta$, and at most $k$ choices of $(a,b)$ once the degrees are fixed. Hence
$\Sigma_0\le k\sum_{\delta<k}2^\delta\big(\sum_{e<k-\delta}2^{e/2}\big)^2\le k\sum_{\delta<k}2^{k}(\sqrt2-1)^{-2}\le 6k^22^k$.
\end{proof}

\begin{remark}
$\Sigma_0$ is the quantity computed exactly in \cite[Lemma~7(1)]{SHS}: $\Sigma_0=(3k-3)2^{k-2}+1$ for $k$ odd and $(3k-4)2^{k-2}+1$ for $k$ even.
Lemma~\ref{lem:pairs} is a self-contained weaker bound; with the exact value the constant $120k^3$ in Theorem~\ref{thm:col}(ii) becomes $8k^{3/2}$.
The use of the spaces $E_\rho$ below parallels the proof of \cite[Theorem~38]{SHS}.
\end{remark}

\begin{theorem}\label{thm:col}
(i) For every $w\ne0$, $\mathbb E[X_w]=(2^k-2)/(2^k-1)$.

(ii) For every $k\ge3$ and every $\varepsilon\in(2^{2-k},1)$,
\[
\frac{1}{2^k}\#\Big\{w\in\F_2^k:\ \big|\mathbb E[X_w(X_w-1)]-1\big|>\varepsilon\Big\}\;\le\;\frac{120\,k^3\,2^{-k/2}}{(\varepsilon-2^{2-k})^2}.
\]
Consequently, for almost every sequence $(w_k)\in\prod_k\F_2^k$, $\mathbb E[X_{w_k}]\to1$ and $\mathbb E[X_{w_k}(X_{w_k}-1)]\to1$.
\end{theorem}

\begin{proof}
Write $\delta=\delta_w$ and $\lambda=\kappa c$, which is uniform on $F^*$. (i) $\sum_{\lambda\ne0}\#\Phi_\delta^{-1}(\lambda)=2^k-\#\Phi_\delta^{-1}(0)$ and
$\Phi_\delta^{-1}(0)=\{0,\psi^{-1}(\delta)\}$, of size $2$ for $\delta\ne0$.

(ii) Let $S(\delta)=\#\{(y,y'):y\ne y',\ \Phi_\delta(y)=\Phi_\delta(y')\}$; then $n\,\mathbb E[X_w(X_w-1)]=S(\delta)-2$ for $w\ne0$. For $a\ne0$,
$\Phi_\delta(y+a)+\Phi_\delta(y)=\ell_a(y)+a\psi(a)+\delta a$ with $\ell_a(y)=y\psi(a)+a\psi(y)$, which is $\F_2$-linear in $y$. Let $d_a=\dim\ker\ell_a$ and
$C_a=\{\delta:\delta a\in a\psi(a)+\operatorname{Im}\ell_a\}$, an affine subspace of codimension $d_a$ with direction $D_a=a^{-1}\operatorname{Im}\ell_a$. Then
$S(\delta)=\sum_{a\ne0}2^{d_a}\mathbf 1_{C_a}(\delta)$, whose mean over $\delta\in F$ is $m=\sum_{a\ne0}1=n$.

Put $\rho(a)=\psi(a)/a$, $E_\rho=\{y:\psi(y)=\rho y\}$ and $E^*_\rho=\{\theta:\psi^*(\theta)=\rho\theta\}$, where $\psi^*$ is the adjoint of $\psi$ for
$(u,v)\mapsto\Tr(uv)$. Then $\ker\ell_a=E_{\rho(a)}$. The adjoint of $\ell_a$ is $z\mapsto z\psi(a)+\psi^*(za)$, so $\theta\in D_a^\perp$ iff
$\ell_a^*(\theta/a)=0$ iff $\psi^*(\theta)=\rho(a)\theta$: $D_a^\perp=E^*_{\rho(a)}$. If $\rho(a)\ne\rho(b)$ then $D_a^\perp\cap D_b^\perp=0$, so
$D_a+D_b=F$ and $|C_a\cap C_b|=2^{k-d_a-d_b}$. Therefore
\[
\sum_{\delta\in F}(S(\delta)-m)^2=\sum_{a,b\ne0}2^{d_a+d_b}\big(|C_a\cap C_b|-2^{k-d_a-d_b}\big)\le\sum_{\rho(a)=\rho(b)}2^{2d_a}2^{k-d_a}
=\sum_v(2^{d_v}-1)^2\,2^{k+d_v},
\]
where $v$ runs over the values of $\rho$ and $\{a:\rho(a)=v\}=E_v\setminus\{0\}$ has $2^{d_v}-1$ elements. Here $\sum_v(2^{d_v}-1)^2=\Sigma_0$ and
$2^{d_v}\le2(2^{d_v}-1)\le2\Sigma_0^{1/2}$, so by Lemma~\ref{lem:pairs} the sum is $\le2^{k+1}\Sigma_0^{3/2}\le 30\,k^32^{5k/2}$. Since
$|\mathbb E[X_w(X_w-1)]-1|\le|S(\delta_w)-m|/n+2/n$ for every $w$, $2/n\le2^{2-k}$ and $n^2\ge2^{2k-2}$, Chebyshev's inequality gives (ii). The bound
is summable in $k$, and so is $\Pr(w_k=0)=2^{-k}$; the last statement follows from the Borel--Cantelli lemma (applied with $\varepsilon=1/j$, $j=1,2,\dots$)
and (i).
\end{proof}

\section{Numerical verification}

The ancillary script \texttt{VERIF\_MELAS\_M2.py} (pure Python) checks:
\begin{itemize}
\item Proposition~\ref{prop:M2} against direct pattern counting, for every $c\in F^*$ and $4\le k\le10$ (a single constant $\kappa$ for all $c$);
\item Proposition~\ref{prop:norm}, for every $P$ with $\deg P<k$, $3\le k\le9$;
\item the worst case $\max_{c}|M_2^{(k,c)}-1|$, for $k\le16$;
\item Proposition~\ref{prop:dual} (equality of the multisets of columns $(N_w(S_c))_c$ and of fibre-size vectors of $\Phi_\delta$), for $k\le8$;
\item Lemma~\ref{lem:pairs}, for $3\le k\le8$.
\end{itemize}
Corollary~\ref{cor:bil} was checked separately for $4\le k\le10$, on about fifty values of $c$ for each $k$. Observed values of $\max_c|M_2^{(k,c)}-1|$ (with the primitive polynomials listed in the
script) are:
\begin{center}
\begin{tabular}{c|cccccc}
$k$ & 8 & 10 & 12 & 14 & 16 & 20\\\hline
$\max_c|M_2-1|$ & 0.2969 & 0.2168 & 0.1245 & 0.0710 & 0.0439 & 0.0156
\end{tabular}
\end{center}
and $\max_c|W(c)|/2^{k/2}<k$ for $4\le k\le20$, consistent with square-root cancellation, which is far stronger than Theorem~\ref{thm:main}.

\medskip
For the columns, the computed values of $\Sigma_0$ agree with \cite[Lemma~7(1)]{SHS}, and the variance of $\mathbb E[X_w(X_w-1)]$ over $w\ne0$ is $0.158,\ 0.104,\ 0.063,\ 0.036$
for $k=6,8,10,12$, while $\max_w\mathbb E[X_w(X_w-1)]\approx(k+1)/2$ in this range, so that the restriction to almost every $w$ in Theorem~\ref{thm:col} cannot be dropped.

\medskip
\noindent\textbf{Status.} Theorems~\ref{thm:main} and \ref{thm:col}: proved. Section~7: verified by computation. The full Conjecture~35 of \cite{SHS}
(all factorial moments, for every sequence $c_k$) remains open.

\medskip
\noindent\textbf{Acknowledgements.} The conjectures, the correspondence between windows and polynomials \cite[Theorems~12--13]{SHS} and the count of \cite[Lemma~7]{SHS} are due to Sac Himelfarb and Schwartz. The energy bound follows
Bagshaw \cite{Bag,Bag2} and Bourgain--Garaev \cite{BG}. Computations and drafting were assisted by Claude (Anthropic).

\end{document}